\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathcal N}
\newcommand{\td}{\operatorname{trdeg}}
\newcommand{\acl}{\operatorname{acl}}

\newcommand{\Plane}{\mathcal H}
\newcommand{\Field}{\mathcal L}
\title{The two-unit welfare constant and\\nested exponential equations in one unknown}
\author{Christopher D. Long\\[3pt]\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}}
\date{January 2, 2027}
\begin{document}
\maketitle
\begin{abstract}
Assume complex Schanuel. The two-unit family minimum of Lin et al.\ is transcendental over the field generated by successive isolated one-variable exponential-polynomial solves with arbitrary finite nesting. Two simultaneous unknowns suffice and are necessary. The proof tracks the first two independent directions of a rational plane encountered during a single solve. The second direction must be a rational function of a root of the first exponential, which is transcendental over the coefficient field. On the welfare surface every such projection has ramification above a nonzero finite value, which contradicts this rationality. Twelve points over the field of order 121 certify all rational directions.
\end{abstract}

\section{The question}
For two-unit fixed-price bilateral trade, let
\[
 \beta=r_{\rm fam}=0.729080362598817711\ldots
\]
be the family minimum of Lin et al.~\cite[Proposition 13.2]{Lin}. Its identification with the unrestricted guarantee is their Conjecture 13.3. We need only the family calculation.

Start with $\overline{\Q}$ in $\C$. At each step choose finitely many equations in at most $h$ unknowns built from current coefficients and the unknowns by addition, subtraction, multiplication and complex exponentiation. Adjoin the coordinates of any isolated complex common zero and take algebraic closure in $\C$. The union over all finite sequences is $\N_h$ of \cite{Nested}. Concatenation makes it an algebraically closed field. Every expression has finite depth, with no common bound. Earlier answers can enter any later coefficient. We also allow divisions defined at the solution in the lower bound. Algebraic closure is taken between solves. Inside an expression the allowed operations do not include selecting an algebraic function of an unknown.

\begin{theorem}\label{main}
Assume complex Schanuel. Then $\beta$ is transcendental over $\N_1$ and belongs to $\N_2$. More precisely, for the field $\Field$ of the stationary parameters in Section~\ref{surface},
\[
 \td_{\N_1}\N_1\Field=2=\td_\Q\Field,\qquad \acl(\Field)\subseteq\N_2 .
\]
Any two of $t,p,\beta,C,I,kI,U,W$ are algebraically independent over $\N_1$.
\end{theorem}

The earlier welfare result \cite[Theorem 1]{Welfare} treats exponentials of scalar multiples of the unknown. The argument bounds in \cite{Towers} apply when the arguments are algebraic over the inputs and coefficients. Here inputs to later exponentials can depend on earlier exponential values from the same solve. The prefix bound of \cite{Nested} permits the very case at issue, a prefix of predimension one meeting the welfare plane in one line. We analyze equality in that bound.

Related precedents include Kirby's depth-one generation problem for exponential fields \cite[Sections 8 and 10]{Kirby} and Kramarenko-Byrd's separation results for finite unary reversion of Puiseux germs \cite{KB}. The latter concern functions in a variable source. Specializing a functional independence statement at a fixed source need not preserve independence. Here the objects are individual complex numbers.

\section{From a scalar solve to a rational function}
For a finite-dimensional rational vector subspace $A$ of $\C$, put
\[
 K_A=\acl\big(\Q(A,\exp A)\big),\qquad
 \delta(A)=\td_\Q K_A-\dim_\Q A .
\]
All closures are field-theoretic in $\C$. Complex Schanuel (SC), assumed throughout, asserts $\delta(A)\ge0$ for every $A$. Call $A$ tight if $\delta(A)=0$. A rational basis suffices to generate $K_A$ up to algebraic closure. As in \cite[Lemma 7.1]{Kirby},
\begin{equation}\label{sub}
 \delta(A+B)+\delta(A\cap B)\le\delta(A)+\delta(B)
\end{equation}
by submodularity of transcendence degree and $K_{A\cap B}\subseteq K_A\cap K_B$. Sums and intersections of tight spaces are tight.

\begin{lemma}[Evaluation, cf.\ {\cite[Lemmas 3 and 4]{Nested}}]\label{evaluation}
Suppose $A$ is tight and the coefficients of a scalar solve lie in $K_A$. At the chosen solution $w$, list all exponential arguments in evaluation order, inner expressions first. If $P$ is the span of $A$ and any prefix, then $\delta(P)\le1$. The final space $B$ is tight and $w\in K_B$.
\end{lemma}
\begin{proof}
Keep an argument when it increases rational rank. A discarded exponential is algebraic over $K_A$ and the earlier retained exponentials, by clearing rational denominators. All arguments are computed from $w$, coefficients and earlier exponentials. Thus $r$ retained arguments cost at most $1+r$ degrees over $K_A$.

For the final list let the retained subtuple be $Nv$, of length $r$, with $N>0$ clearing all denominators so each argument is $a_j+M_jv$ with $a_j\in A$ and $M_j$ integral. On the algebraic locus of $(w,v,\exp v)$ over $K_A$ replace the $j$th exponential by $e^{a_j}Y^{M_j}$ in coordinates $(X,Z,Y)$. Impose equality of each computed input to $a_j+M_j Z$ and the original output equations. All these identities hold on the locus near the point, since they hold at its generic point and the denominators are nonzero there. On $Y=\exp Z$ they recover the original evaluation in order. Isolation fixes $X$ locally, then the retained inputs fix $Z$ and hence $Y$.

The point is smooth on the locus since it is generic over an algebraically closed field of characteristic zero. The $r$ analytic graph equations cut out an isolated point there, so the local dimension is at most $r$ by the analytic dimension theorem. Equivalently the ideal in smooth local coordinates has maximal radical by the analytic Nullstellensatz \cite[Corollary 3.9, author version]{AS}, and the height theorem applies \cite[Proposition 10.60.9]{Stacks}. This bounds $\td_{K_A}K_B(w)$ by $r$, since the latter field is algebraic over the displayed tuple with $K_A$. SC gives $\td_{K_A}K_B\ge r$. This proves both claims, including when $r=0$.
\end{proof}

Let $\Plane=\Q z_1+\Q z_2$ be a tight plane. Suppose $\Field\subset\C$ has transcendence degree two and contains $z_1,z_2,e^{z_1},e^{z_2}$. Then $\acl(\Field)=K_{\Plane}$. For every primitive integer pair $(m,n)$ put
\[
 s=mz_1+nz_2,\qquad Y=e^s=(e^{z_1})^m(e^{z_2})^n .
\]
For each direction choose $T\in\Plane$ independent of $s$ over $\Q$, possibly depending on $(m,n)$.

\begin{proposition}\label{criterion}
Suppose for each such pair there is a $\Q$-embedding of $\Field$ into $\Omega((x))$, for some algebraically closed field $\Omega$ of characteristic zero, with
\begin{equation}\label{arc}
 s=s_0,\qquad T=T_0+x,\qquad Y=Y_0+c x^2+O(x^3),
 \qquad Y_0 c\ne0 ,
\end{equation}
with $s_0,T_0,Y_0,c\in\Omega$ and $s_0$ transcendental over $\Q$. Then $\td_{\N_1}\N_1\Field=2$, even allowing the divisions above.
\end{proposition}
\begin{proof}
The embedding is an ordinary field embedding, with no compatibility with complex exponentiation required. The series for $Y$ is nonconstant, hence transcendental over $\Omega$. Thus $s,Y$ are independent and every rational line in $\Plane$ has predimension one. Follow a finite tower, using Lemma~\ref{evaluation} at every step starting with $A=0$. Its tight endpoints meet $\Plane$ in zero or the whole plane by \eqref{sub}.

Suppose a first step goes from $A\cap\Plane=0$ to $B\supseteq\Plane$. A single argument increases intersection dimension by at most one. Let $j$ be the first index giving a line and $\ell$ the first giving the plane. Take $P$ just before $\ell$, and $s$ a primitive generator of the line in the chosen coordinates. Now
\[
 1\ge\delta(P)\ge\delta(P\cap\Plane)+\delta(P+\Plane)\ge1 .
\]
Choose a basis of $P$ modulo $A$ by retaining actual arguments before $j$, using $s$ in place of argument $j$, and extending with actual arguments up to $\ell-1$. The replacement works since $s$ was absent before $j$. Denote the other basis elements by $b_1,\ldots,b_a$. Choose $N>0$ clearing the coefficients of all prefix arguments in this basis modulo $A$. Set
\[
 F=K_A(w,e^{b_1/N},\ldots,e^{b_a/N}),\qquad R_*=e^{s/N}.
\]
All exponentials before $j$ lie in $F$ since their expansions have zero $s$ coefficient. The input at $j$ is therefore in $F$, and so is $s$, by linear combination with earlier inputs and $A$. All exponentials before $\ell$ lie in $F(R_*)$ as Laurent monomials times constants. Consequently all their inputs and the input at $\ell$ lie there. In particular
\[
 T\in F(R_*),\qquad K_P\subseteq\acl(F(R_*)).
\]
The latter inclusion and $\delta(P)=1$ give
\[
 a+2=\td_{K_A}K_P\le\td_{K_A}F(R_*)\le a+2 .
\]
The $a+2$ generators $w,e^{b_1/N},\ldots,e^{b_a/N},R_*$ are therefore algebraically independent over $K_A$. In particular $R_*$ and $Y=R_*^N$ are transcendental over $F$. The rational inclusion for $T$ uses the order of evaluation. Replacing it by algebraicity would lose the obstruction.

To use \eqref{arc} in the presence of these extra coefficients, take a transcendence basis $D$ of $F/\Q(s)$. It remains independent over $\Field$, since $Y$ is transcendental over $F$ and $\Field$ is algebraic over $\Q(s,Y)$. Extend the embedding to $\Field(D)$ using fresh independent constants, enlarging $\Omega$ and taking its algebraic closure. Extend further to $\Field F(R_*)$ in an algebraic closure of $\Omega((x))$ by algebraicity. The image of $F$ consists of constants because each of its elements is algebraic over $\Q(s,D)$, now mapped into the algebraically closed constant field. This also explains why no restriction on the number of auxiliary exponentials is needed. Every $N$th root of $Y$ has a nonzero constant term and zero linear coefficient in $\Omega[[x]]$, by the simple-root criterion in characteristic zero. A reduced rational function over $\Omega$ of this nonconstant root with finite value at $x=0$ has no pole at its constant term. It too has zero linear coefficient. This contradicts $T=T_0+x$.

Thus each final tight space $B$ meets $\Plane$ trivially. Tightness of $B+\Plane$ gives $\td_{K_B}K_B\Field=2$. Every finite list of tower coefficients lies in some such $K_B$, proving the assertion.
\end{proof}

\paragraph{Why rank alone does not suffice.}
Consider $\exp x=2+y$ and $\exp y=3+x$. A positive solution exists by opposite signs of $\exp(\exp x-2)-3-x$ at $1,2$. Any such solution in this interval comes from an isolated scalar solve by this very substitution. Yet every line in its argument plane has predimension one. Indeed, $y/x=a/b$ with $a,b$ positive integers would give
\[
 (3+x)^b=(2+ax/b)^a .
\]
The polynomials are distinct even for $a=b$, so $x$ and $\exp x$ would be algebraic, violating SC. Hence $x,y$ are rationally independent and then algebraically independent by SC. The determinant with rows $\mathrm d(mx+ny)$ and the logarithmic differential of $(2+y)^m(3+x)^n$ is
\[
 \frac{m^2}{2+y}-\frac{n^2}{3+x}\ne0
\]
for every nonzero integer pair. For the direction $s=x$, the complementary coordinate $y=\exp x-2$ explains precisely why \eqref{arc} fails.

\section{The welfare surface}\label{surface}
We recall the coordinates of \cite[Sections 3--5]{Welfare}, from the stationary equations of \cite[(63)--(65), (97)--(101) and Appendix D]{Lin}. With $d=1/\beta-1$, use coordinates $X=(t,p,d,L,r,H)$ and set
\[
 v=(1-t)/2,\quad e=(1+t)/2,\quad \Delta=(p+t)/2,\quad
 q=1-\Delta/L,\quad C=(\Delta+d)q/L,\quad D=r^2-r+C .
\]
Put $k=\sqrt{C-1/4}>0$ and $H=2ik$. The four equations $G=0$ in order are
\begin{align*}
 G_1&=(t+d)L^2-p^2(\Delta+d),\\
 G_2&=d/t^2-2d-1/p-(t+d)/p^2+v(v-r)/(e(v+r)),\\
 G_3&=v^2D-Cr^2,\qquad G_4=H^2+4C-1 .
\end{align*}
In particular $G_3=0$ follows by squaring the formula for $r$ in \cite{Welfare} after isolating the radical. Write
\begin{align*}
 h&=\frac{dr(1-r)}{eD},\qquad R=\frac e{1-r},\qquad
 a=\frac{1/t-1/p}2,\qquad N_0=1/e,\\
 M&=N_0\left(a+1/p-1/L+(q-r)/d+(1/R-1-v)/h\right),\\
 I&=\frac{2(1+d)+dM-3+N_0t-N_0ta}{N_0 C},\\
 U&=\frac{rR}{h(L-\Delta)},\qquad
 V=\frac{(H-2q+1)(H+2r-1)}{(H+2q-1)(H-2r+1)} .
\end{align*}
The physical solution has $0<t<1$, $p,d,L>0$ and $0<r<q<1$. With $\xi=(q-1/2)/k$, $\psi=(r-1/2)/k$ and $W=(\xi-\psi)/(1+\xi\psi)$, the matching and value equations give
\[
 I=\log U=\int_r^q\frac{dy}{y^2-y+C}>0,\qquad kI=\arctan\xi-\arctan\psi .
\]
Hence $z_1=I$, $z_2=HI$ satisfy $\exp z_1=U$ and $\exp z_2=V=(1+iW)/(1-iW)$. The two arguments are rationally independent by their real and imaginary parts. We use $\Field=\Q(t,p,d,L,r,H)$ and $\Plane=\Q I+\Q HI$.

\subsection*{Identifying the component}
We must ensure that formal solutions used later describe the field of this particular point. Use the open chart where the denominators below and above are nonzero and $tv e d\ne0$. The physical inequalities put our point on it, with $tv-eg\ne0$ verified below. Set
\[
 b=(t+d)/t,\quad u=L/p,\quad f=1+2b(u^2-1),\quad
 g=b-1-1/f-b/f^2-2(b-1)t^2 .
\]
Then $G_1=0$ and $G_2=0$ give
\[
 p=tf,\quad d=t(b-1),\quad L=tfu,\quad q=1-\frac{1+f}{2uf},
 \quad C=\frac{buq}{f},\quad r=v\frac{tv+eg}{tv-eg}.
\]
Indeed $tG_2=g+tv(v-r)/(e(v+r))$, so $tv-eg$ cannot vanish when $tv\ne0$. Substitution yields
\begin{equation}\label{six}
 G_3=-\frac{v^3e}{(tv-eg)^2}\Phi(t),\qquad
 \Phi(t)=4Ctg+(tv+eg)\big(tv-(1+v)g\big).
\end{equation}
The sextic $\Phi$ has leading coefficient $(b-1)^2$, and $H^2=1-4C$. Thus $\Field$ is algebraic over $\Q(b,u)$. SC gives $\td_\Q\Field\ge2$ from the two graph pairs, proving equality, independence of $b,u$ and tightness of $\Plane$.

\begin{lemma}\label{component}
Over $\Q(b,u)$ the equation for $H$ is irreducible. Over $\Q(b,u,H)$ the sextic $\Phi$ is irreducible. In particular, any solution on this chart of transcendence degree two over $\Q$ gives an embedding of $\Field$ by substitution.
\end{lemma}
\begin{proof}
The quadratic in $b$ given by $f^2(1-4C)$ has discriminant $32u(u-1)$, hence has simple roots over an algebraic closure of $\Q(u)$ and cannot be a square. For the sextic work in the integrally closed local ring
\[
 A=\mathbb Z[b,u]_{(11,b-3,u-5)} .
\]
Here $2,u,f,b-1$ and $1-4C$ are units. Any monic factor of $\Phi/(b-1)^2$ over $\Q(b,u,H)$ has coefficients integral over $A$, since its roots are integral. If such a coefficient is $a+cH$, its conjugate is integral too. Taking the half-sum and dividing the difference by $2H$, a unit in $A[H]$, shows $a,c$ are integral over $A$ and thus in $A$. We may therefore specialize monic factors at $(b,u,H)=(3,5,5)$ modulo 11, where $C=5$. The monic reduction is
\[
 P(Z)=Z^6+4Z^5-5Z^4+2Z^3+3Z^2-2Z+2 .
\]
Modulo $P$ the remainders of $Z^{11^j}$ for $j=2,3$ have ascending coefficient lists $(3,9,10,5,1)$ and $(5,0,5,5,10,7)$. Subtracting $Z$ gives gcd one with $P$ in each case, while $Z^{11^6}\equiv Z$. Every irreducible factor thus has degree dividing six and dividing neither two nor three. This proves irreducibility. At any solution as stated, $b,u$ must be independent by \eqref{six}. The two irreducibilities then give the embedding successively for $H$ and $t$, and the remaining coordinates are rational. No absolute irreducibility assumption is needed.
\end{proof}

Already $d$ must be transcendental over $\Q$. Otherwise substituting $t=d/(b-1)$ in $\Phi=0$ yields an identity in the independent $b,u$ over $\overline{\Q}$. Its odd part in $u$ is $4tgbu/f$ since $C=bu/f-b(1+f)/(2f^2)$. This is nonzero as $d\ne0$ and $g$ is nonconstant in $f$. This argument for $\beta$ does not require the pairwise determinant tests of \cite{Welfare}.

\section{Ramification in every direction}
Fix a primitive $(m,n)$ and on this surface set
\[
 s=(m+nH)I,\qquad Y=U^m V^n,\qquad
 T=\begin{cases}HI&11\nmid m,\\ I&11\mid m.\end{cases}
\]
The choice makes the change of coordinates from $(I,HI)$ invertible modulo 11. Use the six functions $\Psi=(G_1,G_2,G_3,G_4,s,T)$ and their Jacobian $B=\partial\Psi/\partial X$. Where $B$ is invertible, define the derivation $\partial_T$ on rational functions of $X$ by the column $B^{-1}\mathbf e_6$, with $\mathbf e_6$ the sixth coordinate vector. Put
\[
 J=m\frac{\partial_T U}{U}+n\frac{\partial_T V}{V},\qquad J_T=\partial_T J .
\]
These are algebraic differentiations. They use no exponential identity on a neighborhood of the physical solution.

\begin{lemma}\label{finite}
For every primitive pair the reduction modulo 11 has a point over $\mathbb F_{121}$ on our chart with
\[
 G=0,\quad J=0,\quad UV\det(B) J_T\ne0 .
\]
\end{lemma}
\begin{proof}
Use $\eta^2=2$ over $\mathbb F_{11}$, encoding $a+c\eta$ by $a+11c$ for $0\le a,c<11$. Use $(m,n)=(1,j)$ for $0\le j\le10$ and $(0,1)$ for $j=\infty$. Scaling this pair by a nonzero residue scales $\det B,J,J_T$ by the same residue, since $\partial_T$ is unchanged. The following table gives the inputs and the two nonzero derivative tests.
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$j$ & $b$ & $u$ & $t$ & $H$ & $\det B$ & $J_T$\\
\midrule
0&4&8&4&22&1&2\\
1&2&4&3&7&1&9\\
2&5&8&3&2&1&3\\
3&7&61&80&36&99&56\\
4&4&58&29&36&73&112\\
5&3&15&17&22&60&15\\
6&3&15&17&99&60&15\\
7&4&58&29&96&73&112\\
8&7&61&80&96&99&56\\
9&5&8&3&9&1&3\\
10&2&4&3&4&1&9\\
$\infty$&2&4&3&4&10&10\\
\bottomrule
\end{tabular}
\end{center}
For clarity, here are arithmetic instructions to verify the table. Reconstruct $p,d,L,r$ by Section~\ref{surface} and check $G=0$ and the nonvanishing conditions on the chart. Compute the columns of $B$ as the linear coefficients of $\Psi(X+\mathbf e_i x)$. Solve
\[
 B X_1=\mathbf e_6,\qquad B X_2=-[x^2]\Psi(X+X_1x).
\]
At $X+X_1x+X_2x^2$ modulo $x^3$, write $U=U_0+U_1x+U_2x^2$ and similarly for $V$. In every row $U_0 V_0\ne0$, $mU_1/U_0+nV_1/V_0=0$ and the last column is
\[
 m\left(2U_2/U_0-(U_1/U_0)^2\right)
 +n\left(2V_2/V_0-(V_1/V_0)^2\right).
\]
These are $J$ and $J_T$ because $\Psi$ changes by exactly $\mathbf e_6 x$ through degree two. The script \texttt{verify.py} implements these calculations.
\end{proof}

\begin{proposition}\label{lift}
The welfare field satisfies \eqref{arc} for all primitive pairs.
\end{proposition}
\begin{proof}
Use the actual integers $m,n$ in the equations. Work over the complete unramified quadratic ring $\mathbb Z_{11}[\sqrt 2]$ with the indicated residue field. Choose $s_0$ lifting the residue of $s$ and transcendental over $\Q$, possible by uncountability of the residue class. The Jacobian determinant of $(G,s,J)$ is $\det(B)J_T$ by replacing the last row. It is a unit by Lemma~\ref{finite}. Multivariate Hensel lifting therefore gives a point with $G=0,s=s_0,J=0$, preserving all unit conditions. Denominators can be cleared locally since they are units. Explicitly, a solution modulo $11^j$ is corrected by $11^j$ times a vector modulo 11. The linear system for that vector has the same invertible reduced Jacobian at every stage, so completeness gives the lift.

Write $T_0,Y_0$ for the values there. Over an algebraic closure $\Omega$ of the fraction field, solve formally
\[
 \Psi(X(x))=(0,0,0,0,s_0,T_0+x)
\]
with this initial point. At every positive order the linear system has matrix $B$ at that point. Along the resulting arc $Y'/Y=J$ and $J'=J_T$, so
\[
 Y=Y_0+\tfrac12 Y_0 J_T(0)x^2+O(x^3)
\]
with nonzero quadratic coefficient. Since $s_0,T_0+x$ are algebraically independent over $\Q$, the arc coordinates generate a field of transcendence degree at least two, and \eqref{six} bounds it above by two. Lemma~\ref{component} identifies the required embedding. Only the rational functions on the surface were lifted. We never interpret the complex exponential over a finite or local field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Propositions~\ref{criterion} and~\ref{lift}. Since $\beta=1/(1+d)$ is transcendental over $\Q$ and extends to a transcendence basis of $\Field$, it stays transcendental over $\N_1$. We give direct finite checks for the additional assertions, which also follow from \cite[Theorem 1]{Welfare} for the pairs over $\Q$ and \cite[Proposition 4]{Towers} for the upper bound.

At row $j=3$ take the ordered list
\[
 (t,p,d,H,I,HI,U,V).
\]
For each of its 28 pairs $a,b$ in list order, append $\mathrm da,\mathrm db$ to the four rows $\mathrm dG$ and take the determinant in the coordinate order $X$. The product of these determinants has code $105$. Appending instead the rows
\[
 \mathrm dI-\mathrm dU/U,\qquad \mathrm d(HI)-\mathrm dV/V
\]
gives determinant of code $21$. Both checks use the same linear coefficients as Lemma~\ref{finite}. These determinants are nonzero in $\Field$ since their values at the lifted center of the arc for $(1,3)$ are units and the arc gives a field embedding.

The differentials of $X$ span the two-dimensional space of field differentials over $\Q$ in characteristic zero. The four rows $\mathrm dG$ thus account for all relations. Each indicated pair is independent, hence algebraically independent. Replacing $d,H,HI,V$ by $\beta,C,kI,W$, respectively, preserves pairwise transcendence degrees since each replacement is interalgebraic over $\overline{\Q}$. The relative degree two already proved preserves all these pairs over $\N_1$.

For the upper bound take the polynomial relations $P$ over $\overline{\Q}$ of $(z_1,z_2,U,V)$. The rows
\[
 \big(P_1+U P_3,\ P_2+V P_4\big)
\]
of evaluated partial derivatives after exponential substitution span dimension two. Otherwise a nonzero common null vector $(a,b)$ over $\overline{\Q}(z_1,z_2,U,V)$ would prescribe a derivation on that field by giving the four generators derivatives $(a,b,Ua,Vb)$. Annihilating all relations makes the prescription well defined. Extend it through the algebraic extension to $\acl(\Field)$ by separability. Its values on $X$ are killed by the four rows $\mathrm dG$ and the two logarithmic rows above. Invertibility forces these values to vanish, contradicting $(a,b)\ne0$. Two independent rows now give an isolated zero in two unknowns by the inverse function theorem. Subsequent scalar solves give the exponentials, proving $\acl(\Field)=K_{\Plane}\subseteq\N_2$.
\end{proof}

\paragraph{Reproduction and methodology.}
The submitted ancillary files are in \texttt{anc/}. Run \texttt{python3 anc/verify.py} with assertions enabled. The table supplies all inputs, so reproducing the search is unnecessary. A separate \texttt{liftcheck.py} checks the table by integer differences modulo $11^3$. It lifts the coordinates arbitrarily and displaces $T$ by $\pm11$ while holding the lifted $G,s$ fixed modulo $11^3$. For the two ratios $Y_\pm/Y$ the difference divided by $22$ recovers $J$ modulo 11, and the sum minus two divided by $121$ recovers $J_T+J^2$ modulo 11. Here $J$ vanishes modulo 11. These checks require no choice of a transcendental lift.

The author directed the investigation. OpenAI ChatGPT and Codex developed the argument, drafted the text and programs, searched the literature and conducted the checks. These are mathematical arguments with finite arithmetic certificates, without formal proof verification.

\end{document}